\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,hmargin=1.05in,vmargin=1in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor}
\usepackage[round,authoryear]{natbib}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{163854}
\definecolor{sea}{HTML}{006859}
\hypersetup{pdftitle={Empty bands in Gaussian samples},
pdfauthor={Joshua Nunley},colorlinks=true,citecolor=sea,linkcolor=ink,urlcolor=sea}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathcal N}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\cU}{\mathcal U}
\newcommand{\Law}{\operatorname{Law}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\mat}{X}
\allowdisplaybreaks[1]
\newcommand{\fin}{\hfill$\square$\par}

\begin{document}
\title{Empty bands in Gaussian samples}
\author{Joshua Nunley}
\date{December 2026}
\maketitle
\begin{abstract}
How many independent standard Gaussian points per dimension can a
hyperplane through the origin keep at distance at least $a$?
Write $p$ for the probability that one new point falls within distance
$a$ of a fixed hyperplane. We give two sharp capacities. As $a$ decreases
to zero, the unrestricted capacity times $p$ is
$\log(1/a)+\log\log(1/a)+O(1)$. If the fitted direction must be stable
under small Gaussian perturbations, the same product tends to a finite
positive constant. Exactly the same restricted capacity holds for
arbitrary procedures using a vanishing fraction of the entries' worth of
adaptive linear measurements. We specify the constant by a one-dimensional
recursion with error bounds. Below this second capacity, achieving every
constraint with products of width $w=o(n)$ takes $\log^*(n/w)+O(1)$
rounds on $n$ points. The proof gives a matching theorem for prescribed
lists of vectors in any fixed dimension. The theorems
are proved in Lean.
\end{abstract}
\section{How many points can we separate from a plane?}

Let $X$ have $n$ rows $x_i^\top$ of independent standard normal entries
in dimension $d$. We may choose any unit vector $q$ after observing the
sample. We ask for
\begin{equation}\label{eq:band}
                  |x_i^\top q|\ge a\qquad(1\le i\le n).
\end{equation}
The signs are free. In particular, a feasible solution splits the
sample with a margin, without constraints on the sizes of the two
parts. This is the Gaussian furthest hyperplane problem of
\citet[Appendix B]{fhp}, in the normalization obtained by multiplying
their rows by $\sqrt d$. It is also the spherical perceptron with a
symmetric exterior constraint.

Let $n,d\to\infty$ with $n/d\to\alpha\in(0,\infty)$ and fix $a>0$.
A procedure is measurable and may use an independent random seed.
We consider unrestricted search and two separate restrictions.
\begin{itemize}
\item A stable procedure may see all of $X$. Writing $X'$ for an
independent copy, require with the same seed $\omega$ that
\begin{equation}\label{eq:NS}
 \lim_{\rho\uparrow1}\limsup_{n\to\infty}
 \E\left\|q(X,\omega)-q(\rho X+\sqrt{1-\rho^2}X',\omega)\right\|^2=0 .
\end{equation}
We measure stability of the returned unit vector, including its sign.
\item A procedure with limited access sees only the replies to at most
$o(nd)$ scalar queries $\tr(A^\top X)$. It chooses each real matrix
$A$ from the seed and previous replies. The budget is deterministic.
No continuity or running time condition is imposed.
\end{itemize}
For each model, capacity means success with probability tending to one
for some sequence of procedures strictly below the threshold, and
success probability tending to zero for every such sequence strictly
above it. We make no assertion at equality.

\begin{theorem}[Capacities]\label{th:bandgap}
There are finite positive capacities $\alpha_{\rm all}(a)$ for
unrestricted search and $\alpha_{\rm st}(a)$ for either restriction.
Below the latter one procedure satisfies both restrictions.
With $p=\PP\{|\N(0,1)|<a\}$ and natural logarithms,
\begin{align}
 p\,\alpha_{\rm all}(a)
   &=\log(1/a)+\log\log(1/a)+O(1),\label{eq:bandall}\\
 p\,\alpha_{\rm st}(a)&\longrightarrow 2/\mathfrak m
                   \qquad(a\downarrow0).\label{eq:bandstable}
\end{align}
Equation~\eqref{eq:bandprice} gives the two capacities for every fixed
$a$. Sections~\ref{sec:control} and~\ref{sec:precision} specify
$0<\mathfrak m<\infty$ and give finite approximations.
\end{theorem}

Thus for small fixed $a$ there is a range of loads of diverging
multiplicative width where access to the full matrix can help only
if the chosen direction is sensitive to perturbations. The limits in
the theorem take dimension first. We have no general polynomial-time
lower bound.

\lead{Product queries.}
One round requests $XV$ and then $X^\top H$, with $H$ allowed to use
the forward reply. Both requests may use the entire previous history.
Each has at most $w$ columns and may be empty. Only these products
are available. Write $\log^* x$ for the least number of successive
natural logarithms that bring $x$ to at most one.

\begin{theorem}[Rounds]\label{th:bandround}
Let $1\le w=o(n)$ be a deterministic integer width. At every fixed
$\alpha<\alpha_{\rm st}(a)$ a stable procedure succeeds with high
probability in $\log^*(n/w)+O(1)$ rounds. At any fixed $\alpha>0$,
a procedure with at most $\log^*(n/w)-C$ rounds has success probability
tending to zero for a sufficiently large constant $C$, even without
stability.
\end{theorem}

For width one this requires an unbounded number of products. For
width close to linear it is the ratio $n/w$ which controls the count.
The upper bound uses $O((n+d)w(1+\log^*(n/w)))=o(nd)$ scalar
observations.

\subsection{Related results}

\citet[Table 1 and reference 50]{sunicm} reports the small-margin
algorithmic exponent $a^{-1+o(1)}$ for the spherical exterior constraint,
crediting Huang and Sellke. See also the stochastic controls of
\citet[pp.~5--7]{hss} and the companion work announced there.
This exponent allows logarithmic factors. Our comparison uses the
two specified classes, gives their common leading constant and
establishes the logarithmic separation from unrestricted feasibility.
\citet[Theorems 1.7--1.9]{fu} treat spherical volume, Ising capacity
and spherical half-space capacity. The exterior constraint with
spherical weights requires a passage to simultaneous satisfaction.
For the second moment with even constraints see also \citet{du}.

For the binary perceptron \citet[Theorem 2 and Section 5]{zhangsun}
obtain sharp iterated logarithmic complexity using conditional Gaussian
bounds and successive fresh blocks. We use related ideas for the
continuous spherical problem. Here the round bounds allow any sublinear
parallel width. Our proof also handles fitting whole lists of vectors
with an exactly orthonormal frame. A related use of sparse vector
estimates and repeated truncation for frame representations appears in
\citet{lv}.

\lead{Proof outline.}
Two earlier projection theorems describe fits in quadratic mean.
Even one bad row can violate~\eqref{eq:band}. We first show how to
correct all exceptional rows on the original sample, then obtain the
unrestricted asymptotics by counting active constraints and taking a
second moment. For the restricted asymptotics we follow the mass of a
one-dimensional profile under alternating Gaussian averaging and
quadratic minimization. The sharp round count in Section~\ref{sec:bandround}
uses a different correction with independent blocks.

\section{From distributions to lists}\label{sec:region}

Fix $r\ge1$, write $u=\alpha^{-1/2}$ and let $Q$ have $r$ orthonormal
columns in $\R^d$. Write $\widehat\mu_Q$ for the empirical law of
the rows of $XQ$. We extend~\eqref{eq:NS} to the Frobenius norm of
the frame. For a row array $Z$ set $\|Z\|_n=\|Z\|_F/\sqrt n$.
In a coupling of two laws take the root mean square or the essential
supremum of Euclidean distance. Infimizing gives $W_2$ and $W_\infty$
respectively. For two lists of equal length either distance can be
attained by a permutation, by decomposing a doubly stochastic matrix.
For the latter distance only permutations in the support are used.

\subsection{The two inputs}

We give the conventions needed to apply the projection theorems of
\citet{full,access}. A schedule $S$ is a continuous nondecreasing
matrix path from zero to $I_r$ on $[0,1]$, in positive semidefinite
order. Let $B$ start at zero with continuous independent Gaussian
increments of covariance $\dd S$ and mean zero. Its past $\cF_t$
includes an independent atomless seed from the beginning.
For a continuous nondecreasing positive definite matrix price $K$ put
\begin{align*}
 V(S,K)&=\int_0^1 K_t:\dd S_t,\\
 C_{S,K}(D)&= K_0:M(D)+
  \int_0^1 M(D-\E[D\mid\cF_t]):\dd K_t,\qquad M(D)=\E DD^\top,\\
 I_{S,K}(\mu)&=\inf\{C_{S,K}(D):\Law(B_1+uD)=\mu\}.
\end{align*}
The colon is the trace inner product. Use entrywise Stieltjes integrals
and square-integrable terminal random vectors $D$. All proposed laws
have finite second moment. Say that a test passes if
$I_{S,K}(\mu)\le V(S,K)$.
\begin{enumerate}
\item $\cU_r(u)$ requires every piecewise linear schedule and
every compatible price to pass. Compatibility means
$K_t^{-1}=C+\int_t^1\lambda(s)\,\dd S_s$ for a positive definite
constant $C$ and a nonnegative nondecreasing scalar step function
$\lambda$. With constant mark, Section 3, Theorem 7 and Lemma 8
of \citet{full} identify the possible weak limits under unrestricted
search with $\cU_r(u)$, almost surely. Each fixed law there admits
fits with $W_2$ error tending to zero.
\item $\cL_r(u)$ requires one schedule on which every price passes.
By Theorem 1 and the one-schedule theorem in Section 8
of \citet{access}, for either restriction the distance in $W_2$
from the returned law to $\cL_r(u)$ tends to zero in probability.
For a fixed target in this region there are stable procedures using
a constant number of products of width $r$ whose laws converge in
$W_2$ in probability to a fixed law arbitrarily close to the target.
Here we use the construction in Section 3 of that paper, before fixing
the row seeds. With those seeds shared in the two runs, the same
Lipschitz extension estimate applies conditionally on the seeds,
and the failure probabilities vanish on averaging. The construction
couples the rows to an iid sample with error vanishing
in $\|\cdot\|_n$. The limiting law has the form $\Law(B_1+uD)$, with
$\E\|D\|^2\le r$, and the same construction with aspect parameter $u'$
has limit $\Law(B_1+u'D)$. The Gaussian increments, seed and displacement
can be kept fixed in this comparison.
\end{enumerate}
In particular the restricted fit can be initialized on a fixed
fraction of the columns. One can serialize any fixed finite requests
in blocks of width $r$.

Both regions are weakly compact. The constant identity price gives
$\E\|D\|^2\le r$ in the infimal sense and hence tightness with a
uniform second moment bound. The test cost $I$ is lower semicontinuous
under weak convergence of laws and uniform convergence of schedules
for each fixed continuous price \citep[Section 3.1]{full}.
Indeed retain the Gaussian path and predictors on a finite grid.
Each next increment remains independent of earlier records in a weak
limit, so the seed and successive increments can simulate those records.
Squared prediction losses are lower semicontinuous and actual
conditional predictors do at least as well. Step approximation of $K$
costs at most the uniform price error times $\E\|D\|^2$, by
orthogonality of prediction increments. The budget $V$ is continuous
by integration by parts. For $\cL_r(u)$ first take a subsequential
uniform limit of the schedules parametrized by $\tr S_t=rt$.
These paths are $r$-Lipschitz and flat intervals carry no information.

\begin{theorem}[Matching every row]\label{th:worstrow}
Let $\nu_n$ be prescribed deterministic lists of $n$ points whose laws
converge to $\nu$ in $W_2$. Under unrestricted search,
\[
 \min_Q W_\infty(\widehat\mu_Q,\nu_n)
  \longrightarrow \min_{\mu\in\cU_r(u)} W_\infty(\mu,\nu)
                     \qquad\text{in probability}.
\]
For either restriction replace $\cU_r(u)$ by $\cL_r(u)$ on the
right. Every fixed smaller tolerance fails with probability tending to
one, and every fixed larger tolerance is attained with high probability
by one procedure meeting both restrictions. For $r\le w=o(n)$ it can
use $\log^*(n/w)+O(1)$ rounds. When list entries are uniformly bounded
this count is necessary up to an additive constant at any such fixed
finite tolerance.
\end{theorem}

We first prove the assertion without the sharp round count. This
gives a useful correction on the original matrix. Section~\ref{sec:bandround}
will prove the sharper upper bound and its converse.

\section{Correcting the exceptional rows}\label{sec:repair}

The preliminary estimate needs the matrix as it stands. The set of
bad rows and the targets may both depend on the entire sample.

\begin{lemma}[Correction on the frame]\label{lem:rowpatch}
Fix $a>0$. Consider an array $Y$ of desired row values whose energy on every set of $\eta n$ or fewer rows is small, in the sense
\[
              \max_{|I|\le\eta n}\|Y_I\|_F/\sqrt n\le c_0
\]
for a sufficiently small constant $c_0=c_0(u)>0$ and some fixed $\eta>0$. On events of probability tending to one, simultaneously for all such arrays and frames $Q^0$ with $\|\mat Q^0-Y\|_n\le\delta$ for sufficiently small fixed $\delta=\delta(a,\eta,u)>0$, one can achieve
\[
            \max_i\|(\mat Q)_i-Y_i\|\le 2a,\qquad
            \|Q-Q^0\|_F\le C\|\mat Q^0-Y\|_n
\]
in $O(\log n)$ products of width $r$. If the hypotheses hold with high probability and $Q^0,Y$ are noise-stable in Frobenius norm and $\|\cdot\|_n$, respectively, the resulting frame is noise-stable. For the array, stability in probability suffices.
\end{lemma}

\textit{Proof.}
Work on the event where $A=\mat/\sqrt n$ has operator norm bounded by $L$ and
$\|A^\top v\|\ge c\|v\|$ for every $v$ supported on at most $\eta n$ rows, decreasing $\eta$ if necessary. The operator bound follows by nets of fixed mesh on the two
unit spheres and a Gaussian tail. For a fixed unit vector $v$,
$n\|A^\top v\|^2$ has law $\chi^2_d$. Use a net of mesh $u/(8L)$
on each support of size $\lfloor\eta n\rfloor$. The total log size
is at most $n\eta\log(C_{u,L}/\eta)$, up to rounding. A chi-square
lower tail below $d/2$ wins for small $\eta$. Extend by the operator
bound to get, for example, $c=u/4$. Define $E$ by subtracting from every row of $\mat Q-Y$ its projection on the closed ball of radius $a$ about zero. Use the iteration
\[
   H=(I-QQ^\top) A^\top E/\sqrt n,\qquad
   Q^+=\big(Q(I-\tfrac{\gamma^2}4H^\top H)-\gamma H\big)
        \big(I+\tfrac{\gamma^2}4H^\top H\big)^{-1}.
\]
Since $Q^\top H=0$, the first factor of $Q^+$ has Gram matrix
$(I+\tfrac{\gamma^2}4H^\top H)^2$, so $Q^+$ is a frame.
Its objective is $f(Q)=\|E\|_n^2/2$, with Euclidean gradient $A^\top E/\sqrt n$ of Lipschitz constant at most $L^2$. The residual map is nonexpansive. As long as $Q$ stays within a small fixed distance $b$ of $Q^0$, its rows of violation are at most $(\delta+Lb)^2n/a^2\le\eta n$. For any such set $I$ the operator norm of $(AQ)_I$ is at most $c_0+\delta+Lb\le c/2$, choosing constants sufficiently small. Hence
\[
       (c/2)\|E\|_n\le\|H\|_F\le L\|E\|_n .
\]
For $\gamma\|H\|_F\le2$ the frame $Q^+$ is within $\gamma^2\|H\|_F^2$ of $Q-\gamma H$ in Frobenius norm. The gradient is bounded in this neighborhood. Taylor's inequality thus gives $f(Q^+)\le f(Q)-\gamma\|H\|_F^2/2$ for small fixed $\gamma>0$. Consequently $\sqrt{2f}$ decreases geometrically. The sum of movements is at most $C\delta$, which closes the neighborhood bound by reducing $\delta$. Taking a sufficiently large multiple of $\log n$ iterations makes $\|E\|_F\le a$.

For stability, any fixed number of these iterations preserves continuity in probability under the coupled noise in~\eqref{eq:NS}, since the normalized matrices have bounded operator norm with high probability and their difference is $O_p(\sqrt{1-\rho})$ in that norm. One iteration is Lipschitz in the matrix, the targets and the frame with a constant independent of the dimensions, because the residual map is nonexpansive and the inverse has norm at most one. The remaining movement after $j$ iterations is bounded by $C\delta e^{-c'j}$ on the same event. First make this tail small, then let the correlation tend to one. Boundedness of the output frame gives the assertion in mean square.\fin

\textit{Proof of Theorem~\ref{th:worstrow}.}
Weak limits of couplings preserve every closed distance constraint,
so $W_\infty$ is weakly lower semicontinuous and the minima are
attained, possibly at infinity. The two confinement statements then
give the lower bounds. Indeed a sequence of successful lists at a
strict improvement would have a weakly convergent subsequence of fits
in the stated region, by tightness. In the restricted case one can
select realizations from any subsequence with success probability
bounded below, imposing distance to $\cL_r(u)$ tending to zero.

Let the proposed right side be $b<\infty$ and take an optimal coupling of $\nu$ to $\mu$ in the indicated region. There are deterministic matched lists with first marginal $\nu_n$, second marginal $\mu_n\to\mu$ in $W_2$ and every distance at most $b$. Indeed draw iid coupled pairs, match the first entries to $\nu_n$ with vanishing root mean square error, and translate both members of each pair by the correction. It suffices to fit $\mu_n$ to any prescribed positive maximum error. Its arrays satisfy the energy condition of Lemma~\ref{lem:rowpatch} for some $\eta$ by uniform integrability. For unrestricted search choose a frame with projection law converging in $W_2$ to $\mu$, match to $\mu_n$ in mean square and use the lemma. This proves the first assertion.
For stable search use the finite construction of Section~\ref{sec:region} to give an initial frame $Q^0$ whose empirical law converges in $W_2$ in probability to some $\mu'$ arbitrarily close to $\mu$. This is a stable frame. We detail a stable matching to the list $\mu_n$ since arbitrary optimal matchings need not be continuous.

Choose a finite quantization of $\mu'$ with arbitrarily small mean square error and cells of null boundary mass. Order the cells and give each an interval in $[0,1]$ of length its $\mu'$ mass. Use a measurable function $g$ on these intervals whose law under uniform measure is $\mu$, with conditional law on each interval the partner distribution of that cell in an optimal coupling of $\mu'$ with $\mu$. Write $p$ for the corresponding step function of cell representatives. Then $\|g-p\|_{L^2}$ is small. Order the deterministic list $\mu_n$ so its step function $g_n$ on the $n$ equal subintervals converges to $g$ in $L^2$. Indeed average $g$ on these subintervals and match those averages in quadratic transport to $\mu_n$. The averaging errors vanish by density of continuous functions.

Sort the projected rows first by cell and then by row index, and assign the ordered list to those ranks. Cell frequencies converge, and the empirical quantization error converges by $W_2$ convergence and the boundary condition. The row targets $Y$ thus have arbitrarily small root mean square discrepancy from $\mat Q^0$ with high probability, since the rank-ordered representatives converge to $p$ in $L^2$. Under small input noise the fraction of changed cells tends to zero in probability in the iterated limit, by stability of $\mat Q^0$ in $\|\cdot\|_n$ and the same boundary condition. Every unchanged row moves by at most this fraction of the list in normalized rank. More explicitly, writing $\xi$ for the fraction changing cell
and $D$ for the union of the boundaries, with $Z=XQ^0$ and
tildes for the perturbed run,
\[
 \xi\le \widehat\mu_{Q^0}\{x:\dist(x,D)\le s\}
                     +s^{-2}\|Z-\widetilde Z\|_n^2 .
\]
First choose $s$ small, then the input correlation close to one.
For a continuous $h$ on $[0,1]$ let $h_n$ take the midpoint values
on the equal intervals. The two permutations preserve the cost
of approximation by $h_n$, so
\[
 \|Y-\widetilde Y\|_n\le
  2\|g_n-h_n\|_{L^2}+\omega_h(\xi)+2\|h\|_\infty\sqrt{\xi},
\]
where $\omega_h$ is a modulus of continuity.
Approximate $g$ in $L^2$ by such functions. Thus $Y$ is stable in the required norm. Lemma~\ref{lem:rowpatch} completes the proof. The product count includes forming the projected rows.\fin

\section{The two thresholds and unrestricted search}\label{sec:threshold}

In one dimension use the variance clock $S_t=t$. Then $B$ is a
standard Brownian motion. Write $C_k$ for $C_{S,k}$, so
\[
 C_k(D)=k(0)\E D^2+\int_0^1
       \E(D-\E[D\mid\cF_t])^2\,\dd k(t).
\]
This is a squared Hilbert norm. Equivalently weight orthogonal
increments of the predictor by the price at revelation, including
the initial prediction. This follows by summation by parts, first
for step prices and then by uniform approximation. In particular
cost is monotone in the pointwise price and $C_k(B_1)=\int k$.

Use all positive continuous nondecreasing prices for the restricted
problem. For unrestricted search impose the additional condition that
$1/k$ is concave. Indeed after the time change the compatible
reciprocals are piecewise linear nonincreasing concave functions.
All such positive functions arise, and interpolation approximates
every continuous one uniformly. For a fixed proposed law all its
displacement couplings have bounded second moment, so the price test
passes to this closure.

\begin{proposition}[Price formula]\label{prop:price}
In each model let $F_a=(-\infty,-a]\cup[a,\infty)$. Use the corresponding
price class and square-integrable $\cF_1$-measurable $Y$. Then
\begin{equation}\label{eq:bandprice}
  \frac1{\alpha(a)}
  =\sup_{k:\int k=1}\ \inf_{Y\in F_a\ {\rm a.s.}} C_k(Y-B_1).
\end{equation}
\end{proposition}

\begin{proof}
Write $b$ for the right side. The constant price gives the lower
bound $\E(a-|B_1|)_+^2>0$. Taking $Y=a$ gives the upper bound
$1+a^2$, since $k(0)\le1$. By the price tests, a law in the
corresponding region supported on $F_a$ requires $u^2\ge b$.
This is also necessary along any subsequence with success probability
bounded below, by the weak limits used in Theorem~\ref{th:worstrow}
and closedness of $F_a$.

We claim there is one such law at $u=\sqrt b$. For finitely many
normalized prices form the upward closure of the attainable cost
vectors for a single $Y$ in~\eqref{eq:bandprice}. This set is convex
by mixing with the initial seed. Its closure contains $b\mathbf 1$.
Otherwise strict separation gives nonnegative weights summing to one
whose mixture of prices contradicts the definition of $b$.
Both price classes are convex. Indeed the reciprocal of a mixture
is the weighted harmonic mean of the reciprocals, jointly concave and
nondecreasing in them, as follows from
\[
 (\theta/x+(1-\theta)/y)^{-1}=
 \inf_v\{xv^2/\theta+y(1-v)^2/(1-\theta)\}
                 \quad(0<\theta<1).
\]
Take a sequence approaching the bounds. Any one price controls the
second moments. A weak limit of output laws passes each test by lower
semicontinuity, allowing different couplings for different tests.
Intersect the resulting closed sets of laws with the compact set for
the constant price, always including that test. The finite intersection
property proves the claim.

At $u>\sqrt b$ dilate the law by $1+\epsilon$. In each test the
infimal norm of the new displacement from $B_1$ is at most
$(1+\epsilon)\sqrt b+\epsilon$ by the triangle inequality.
Choose $\epsilon$ small enough that this is less than $u$. Use
deterministic empirical lists in $F_{(1+\epsilon)a}$ converging to the
dilated law in $W_2$, for instance one typical iid sequence.
Theorem~\ref{th:worstrow} with tolerance below $\epsilon a$ gives
the desired success. This proves the threshold claim.
\end{proof}

\subsection{Counting active rows and pairs of directions}
\lead{Unrestricted upper bound.}
Temporarily put $\alpha=n/d$ for the finite system in this calculation. If a solution exists, fix its signs and take the minimum norm vector meeting the resulting signed constraints. It is a nonnegative combination of signed active rows, hence of at most $d$ such rows. For any given subset and signs that vector must also be the unique minimum norm solution of the subset problem, by the same optimality condition. It has norm at most one. The remaining independent rows therefore pass with probability at most $(1-p)^{n-d}$. For $\alpha\ge2$, a union bound gives
\[
       \PP\{\text{feasible}\}
         \le\sum_{j\le d}\binom{n}{j}2^j(1-p)^{n-d}
         \le(2e\alpha)^d \exp[-(n-d)p].
\]
This gives the upper bound in~\eqref{eq:bandall} by taking the dimension limit first.

\lead{Unrestricted lower bound.}
Let $J$ be the uniform mass of feasible directions. For two independent uniform directions of inner product $q$, put $s=\sqrt{1-q^2}$ and let $p_q$ be the probability that two standard normals of correlation $q$ both fall in $(-a,a)$. Then
\[
  \frac{\E J^2}{(\E J)^2}=
     \E_q\left(1+\frac{p_q-p^2}{(1-p)^2}\right)^n,
        \qquad \dd\PP(q)=c_d s^{d-3}\,\dd q,\quad c_d=O(\sqrt d).
\]
Write $L=\log(1/a)$. We claim this ratio stays bounded at fixed small $a$ as $d$ grows if
\[
                  \alpha p\le L+\log L-C
\]
for a sufficiently large absolute constant $C$. For $|q|\le1/2$ we have $p_q-p^2\le C_1 p^2 q^2$ by evenness and two bounded derivatives of the joint density on the small square. Thus $\alpha p^2=o_a(1)$ gives a bounded contribution by Gaussian integration. On the remainder we show
\[
         \frac{\alpha p_q}{(1-p)^2}+\log s\le-c
\]
for some $c>0$. For $s\ge\sqrt a$, use $p_q\le C_2 p\,a/s$ by conditioning on the first normal, and $s\le\sqrt3/2$. For $a\le s\le\sqrt a$ we have $p_q\le p\min(1-c_1,C_2a/s)$ with $c_1>0$ since the conditional standard deviation is at least $a$. Split at $4C_2 a$, using the first bound below the split. For $s<a$,
\[
                  p_q\le p(1-c_2 s/a).
\]
Indeed after changing the second sign if necessary, on a subinterval of width $s/2$ near $a$ the conditional mean is at distance at most $s/2+a s^2$ from $a$. This gives a fixed chance of escape there. With $z=s/a$ the expression to be bounded is then at most
$\log L-C+o_a(1)+\log z-c_3 L z$
using the largest allowed $\alpha$. Maximizing in $z$ proves the claim. The same bounds apply with $n/(d-3)$ instead of $\alpha$ for all sufficiently large $d$ by reserving a unit of slack in $C$. The outer integral is thus exponentially small. The second moment inequality gives positive probability of feasibility, hence the lower bound on capacity by the zero-one statement above away from the threshold.\fin

\section{A recursion for the restricted capacity}\label{sec:control}

For the restricted supremum in~\eqref{eq:bandprice} positive nondecreasing
step prices are equivalent to continuous prices. Majorize either by
the other with arbitrarily close integral and use monotonicity and
homogeneity. In forward time we take the left value at an internal
jump, so the mean known there can be bought before the increase.
Let $T>0$. Take a positive nonincreasing step price $w$ on $[0,T]$ with integral at most one. We use left limits at the right endpoint and right limits elsewhere. Starting from
\[
            F(0,x)=w(0)(1-|x|)_+^2 ,
\]
evolve by the heat semigroup of variance rate one where the price stays constant. At each drop in price set
\begin{equation}\label{eq:banddrop}
 F(t,x)=\inf_z\{ F(t-,x+z)+z^2/\Delta\},\qquad
                  \Delta=1/w(t)-1/w(t-).
\end{equation}
Write $F_w$ for the answer. Define
\[
        m(T)=\sup_w\int_\R F_w(T,x)\,\dd x,\qquad
        \mathfrak m=\lim_{T\to\infty}m(T).
\]
Indeed each operation preserves nonnegativity, symmetry and decrease in $|x|$. For convolution use the representation by symmetric intervals at each level. For~\eqref{eq:banddrop} and $x\ge0$ one can restrict to $z\ge0$. Each drop can only decrease the function, so restricting the price to an initial interval shows $m$ is nonincreasing.

We have
\begin{equation}\label{eq:scaledband}
          1/\alpha_{\rm st}(a)=\sup_w F_w(T,0),\qquad T=a^{-2}.
\end{equation}
To check, in~\eqref{eq:bandprice} rescale space by $1/a$ and time by $1/a^2$. In time remaining the price is $w(t)=a^2 k(1-a^2t)$. With a fixed step price a displacement can be assembled from a terminal shift charged at $w(0)$ and shifts at the jump dates charged at $1/\Delta$ per square. Precisely, the least expected sum of these charges to produce a specified displacement is its prediction cost. For any martingale difference one may use the date of revelation and all later shifts, with total inverse price equal to the reciprocal current price by telescoping. Splitting in proportion to inverse prices minimizes the charge. To spell this out, number the dates in forward order and let
$\Delta_i$ denote the inverse charges, including the terminal term.
For the innovation $d_j$ of the displacement first known at date $j$,
put $p_j=1/\sum_{i\ge j}\Delta_i$. This is the price just before
the increase or the final price at the end. A decomposition into
available shifts writes $d_j=\sum_{i\ge j}d_{ji}$ after orthogonal
projection onto that innovation space. Its charge satisfies
\[
 \sum_{i\ge j}\frac{\E d_{ji}^2}{\Delta_i}-p_j\E d_j^2
     =\sum_{i\ge j}\frac{\E(d_{ji}-p_j\Delta_i d_j)^2}{\Delta_i}.
\]
Include the initial mean in the first innovation. Equality in the
lower bound is achieved simultaneously by summing
$p_j\Delta_i d_j$ over $j\le i$ in shift $i$. Optimizing these shifts backwards gives first the distance to the exterior of $(-1,1)$, then exactly the recursion displayed above. The profiles are bounded and continuous, and the quadratic cost
allows measurable near minimization over rational shifts.
Allowing total budget below one has no effect by homogeneity.

\lead{Bounds on the mass.}
There is a uniform integrable envelope at time one, for every horizon $T\ge1$:
\begin{equation}\label{eq:bandenvelope}
                        F_w(1,x)\le C e^{-c x^2}.
\end{equation}
Indeed for $x\ge0$ and a unit Brownian increment choose the displacement $(1-x-B_1)_+$ so that the result is at least one. Its second moment is bounded by $C e^{-c x^2}$. Its expected conditional variance with $v$ time left is at most $v\,\PP(x+B_1<1)$ by conditional Gaussian Poincar\'e. Integrating against price increases in forward time gives~\eqref{eq:bandenvelope}, since $\int_0^1 w\le1$. Use reflection for $x<0$.

For explicit bounds take
$A(x)=\E(1-|x|-G)_+^2+\PP(G<1-|x|)$ for $G\sim\N(0,1)$.
The first term covers the initial charge and the second controls
the integrated conditional variances. The initial price plus the
sum of price increases times remaining duration is at most one.
Writing $U=(1-G)_+$ and integrating on both sides gives
\begin{equation}\label{eq:envelopebounds}
 \int A=\tfrac23\E U^3+2\E U\le 8,\qquad
 \int x^2 A(x)\,\dd x=\tfrac1{15}\E U^5+\tfrac23\E U^3\le 32 .
\end{equation}
Indeed $\E U^2\le 2$, $\E U^4\le10$ and
$\E U^6\le76$ by the full even moments. Use Cauchy--Schwarz.

\lead{Positive mass.}
Take the unnormalized price one up to time one and $2^{-5j/4}$
on $[2^j,2^{j+1})$ for $j\ge0$. Its integral is at most eight since
$2^{-1/4}<6/7$. An interval of length $t=2^j$ entered with mass $M$
ends before the next drop with height at most $M/\sqrt{2\pi t}$
and Lipschitz constant at most $M/(\sqrt{2\pi e}\,t)$, by the
Gaussian kernel and its derivative. Comparison to zero in
\eqref{eq:banddrop} bounds the optimizing shift by $\Delta$ times
that Lipschitz constant. The lost mass on the positive half-line is
at most the height times this maximal shift, by monotonicity and
translation. Since $\Delta=(2^{5/4}-1)t^{5/4}$, the total loss
is at most
\[
 \frac{2^{5/4}-1}{\pi\sqrt e}\,M^2 t^{-1/4}
             \le \tfrac13 M^2 t^{-1/4}.
\]
The incoming mass never exceeds its initial $2/3$. Thus each drop
leaves at least $7M/9$ and increases the reciprocal mass by at most
$(3/7)t^{-1/4}$. Summation gives mass at least $2/9$. Normalize the
price to obtain $1/36\le\mathfrak m\le8$.

\lead{From mass to height.}
For fixed $S\ge1$ and $T>S$,
\[
             \sup_w F_w(T,0)\le\frac{m(S)}{\sqrt{2\pi(T-S)}}
\]
by ignoring all drops after $S$. For the reverse bound take prices with final mass at least $m(T)-o(1)$. The profile at $T$ is dominated by heat evolution from $S$, and their difference in integral is at most $m(S)-\mathfrak m+o(1)$. The profiles at $S$ are uniformly tight in integral by~\eqref{eq:bandenvelope} and heat domination. Their heat evolutions to $T$ therefore put at least
$\mathfrak m\,\PP(|\N(0,1)|\le b)-o(1)$
mass on $[-b\sqrt T,b\sqrt T]$, for any fixed $b>0$. By monotonicity the maximum of the actual profile is at zero. Thus
\[
   \liminf_{T\to\infty}\sqrt T\sup_w F_w(T,0)
     \ge\frac{\mathfrak m\,\PP(|\N(0,1)|\le b)-m(S)+\mathfrak m}{2b}.
\]
Send $S$ to infinity and then $b$ to zero. The limit is $\mathfrak m/\sqrt{2\pi}$. Equation~\eqref{eq:scaledband} now proves~\eqref{eq:bandstable}. Since $p/a\to2/\sqrt{2\pi}$, the factor in the numerator is two.\fin

\section{Finite bounds for the constant}\label{sec:precision}

The mass formula involves both an infinite horizon and arbitrary
step prices. The following bounds reduce it to finite lists of finite
recursions. The constants are chosen for a simple proof. The resulting
lists can be very large.

\begin{proposition}\label{prop:mass}
For $S\ge2$,
\begin{equation}\label{eq:horizon}
               0\le m(S)-\mathfrak m\le 664 S^{-1/6}.
\end{equation}
Let $0<b<1$, $R=1+b^{1/4}$ and $T=b+R^2 S$. Choose $h=S/N$
for $N$ a positive integer, $\zeta>0$, and put
$D=1+hR^2/b+S\zeta$. Take all positive nonincreasing prices on the
$N$ equal intervals with values in $\zeta\mathbb N/D$ and integral
at most one. Let $M$ be the largest of their masses at $S$.
For $\epsilon,H>0$ and standard normal upper tail $\bar\Phi$,
\begin{align}
 M-664 S^{-1/6}\le\mathfrak m
 &\le (1+\epsilon)R D M
   +4H(1+\epsilon^{-1})\bar\Phi(b^{-1/4})
   +32(1+T)/H^2 .\label{eq:grid}
\end{align}
\end{proposition}

\begin{proof}
Increase a nearly optimal price on $[0,S)$ by $\delta/S$ for
$0<\delta\le1$. This increases its initial value and reduces all
reciprocal differences, so the profile can only increase.
Extend to any larger horizon using $(\delta/S)2^{-5j/4}$ on
$[2^jS,2^{j+1}S)$ for $j\ge0$. The budget is at most $1+8\delta$.
We need a height bound before the new drops. Use the original
time-one estimate with budget $1+\delta/S$ on $[0,1]$. After time one
only heat evolution can increase the value at any particular point
beyond the current profile. At $t=2^j S$ the height is therefore at most
\[
       8(1+\delta/S)/\sqrt{2\pi(t-1)}\le 8/\sqrt t .
\]
In~\eqref{eq:banddrop} an optimal shift is at most $\sqrt{\Delta H_t}$
for incoming height $H_t$, by comparison with zero.
The loss of mass across the drop is thus at most
\[
    2\sqrt{\Delta}\,H_t^{3/2}
        \le 46\delta^{-1/2} S^{-1/4}2^{-j/8},
\]
using $\Delta\le S2^{5j/4}/\delta$. Since $2^{-1/8}<12/13$,
the sum costs at most $598\delta^{-1/2} S^{-1/4}$. Normalize the
price, let the new horizon tend to infinity, and take
$\delta=S^{-1/6}$. The renormalization term $8\delta\mathfrak m$
is at most $64\delta$, proving~\eqref{eq:horizon} with room to spare.
This also proves the lower bound in~\eqref{eq:grid}.

\lead{Truncating the initial price.}
Consider any admissible $w$ at horizon $T$, inserting a cut at $b$.
At backward time $b$, for starting point $x\ge0$, buy the deterministic
shift $c=(R-x)_+$ and complete with the displacement
$(1-x-c-B_b)_+$. This forces a point at least one. The shift known
initially costs $w(b)c^2$, with the lower price if there is a drop
there. In particular, at a cut on a drop split the deterministic
part among all available inverse charges as in Section~\ref{sec:control}.
The second displacement has cost at most
$2\bar\Phi(b^{-1/4})$. Indeed its second moment is at most
$b\bar\Phi(b^{-1/4})$, by integrating
$\E(G-z)_+^2=(1+z^2)\bar\Phi(z)-z\varphi(z)\le\bar\Phi(z)$
for $z\ge0$, with $\varphi$ the standard normal density.
The initial price is at most $1/b$. The remaining conditional
variances are bounded by the time remaining times the same tail
probability, as in Section~\ref{sec:control}. Thus by the squared
norm inequality and reflection,
\[
 F_w(b,x)\le (1+\epsilon)w(b)(R-|x|)_+^2+
             2(1+\epsilon^{-1})\bar\Phi(b^{-1/4}).
\]
This one-sided comparison propagates through all subsequent operations.
For the infimum use the same trial shift on both sides and
$1+\epsilon\ge1$. After the space change $x=Ry$ the comparison
profile with initial height $w(b)R^2$ uses price
$v(t)=R^2 w(b+R^2t)$ over $[0,S]$. It has budget at most one and
$v(0)\le R^2/b$.

\lead{Rounding the rest.}
Postpone each drop of $v$ to the next grid point, omitting drops
rounded to $S$. Round each level up to a multiple of $\zeta$.
Pointwise increase of a price increases its value by the prediction
cost representation. The budget increases by at most $h v(0)+S\zeta$,
by summing the sizes of the delayed drops. Dividing by $D$ gives a
grid price. The integrated comparison profile before division is at
most $R D M$ in the original space units.

Integrate the comparison over $[-H,H]$. Outside, use heat domination
from time one. By~\eqref{eq:envelopebounds} its second spatial moment
is at most $32+8(T-1)$, by expanding the square after an independent
Gaussian increment. This gives the last term in~\eqref{eq:grid}.
Finally $\mathfrak m\le m(T)$, proving the upper bound.
\end{proof}

For example, let $S$ tend through integers to infinity, take
$b=S^{-4}$, $H=S^2$, $\epsilon=1/S$, $h=S^{-6}$ and
$\zeta=S^{-2}$. The bounds converge together because $M\le8$.
Each grid mass can itself be enclosed to arbitrary accuracy. All
profiles have sup norm at most $v_0$ and Lipschitz constant at most
$2v_0$, where $v_0$ is the initial grid price. Heat averaging and
taking the infimum of translates preserve these bounds. Truncate the
final integral by the same second moment bound. For a drop of size
$\Delta$ in reciprocal units search $|z|\le\sqrt{\Delta v_0}$,
using Lipschitz constant $2v_0+2\sqrt{v_0/\Delta}$ in $z$.
For a heat step truncate the normal at a finite radius with the
omitted probability charged at $v_0$, then use interval masses and
the Lipschitz bound. These choices require only finitely many earlier
values at each step. Both operations change by at most the uniform
input error, so local approximation errors can be summed. This is a
convergence guarantee. No numerical value of $\mathfrak m$ is used.

\section{The number of adaptive rounds}\label{sec:bandround}

We prove Theorem~\ref{th:bandround} and the round assertions of
Theorem~\ref{th:worstrow}. Throughout, $r\le w=o(n)$ and $r$ is fixed.

\subsection{Necessity even without stability}

At any fixed positive aspect ratio and for any fixed open ball in
$\R^r$, at most $\log^*(n/w)-C$ rounds give probability tending to
zero of keeping all projected rows outside that ball, for sufficiently
large $C$. The procedure must be fixed before the sample is drawn.

Here are details of the Gaussian representation, including the error
needed for small exceptional sets. Write $m$ for the number of rounds,
$s=2mw+r=o(d)$. Condition on the seed and pad early stopping with empty
requests. Expose the first forward product on an orthonormal block
of $w$ columns padding the requested span. At step $j$ orthogonalize
the transpose request against earlier left blocks, pad to width $w$
and call the result $D_j$. Reveal $X^\top D_j$. Start the next right
block with the polar factor of this answer after projection off all
earlier right blocks. Add the orthogonalized new part of the next forward
request, padded to $w$ columns. At the end use the returned frame
in place of the next request, padding this part to $r$. Query the
new block in the forward direction, using the last such reply only
for analysis. All pads are chosen before the corresponding reply.

Take coordinates of the returned frame in the stacked right blocks.
Write $L_j$ for the rows corresponding to block $j$ and $U_j$ for
its first $w$ rows if $j\ge2$. Let $U_1=0$. Then $\sum_jL_j^\top L_j=I$
and
\[
 XQ=\sum_{j=1}^{m+1}(G_j L_j+\sqrt d\,D_{j-1}U_j)+E,
 \qquad\|E\|_F=O_p(\sqrt s),
\]
omitting the first drift. Here the $G_j$ are independent standard
Gaussian arrays. The left block $D_{j-1}$ is known before $G_j$.

To verify the error, after exposing orthonormal right and left
blocks the remaining noise is a fresh Gaussian matrix projected
off both, by independence of orthogonal Gaussian coordinates.
All earlier transpose answers are in the preceding right span.
Thus the transpose polar coefficient is the square root of a
standard Gaussian Gram matrix with $w$ columns and $d-O(s)$ rows.
The corresponding forward block has this coefficient along
$D_{j-1}$ on its first $w$ columns, zero other known coefficients,
and fresh $G_j$ projected off all exposed left blocks. Gaussian
length tails on a quarter-net give operator error $O_p(\sqrt s)$
from $\sqrt d\,I$ simultaneously for the polar coefficients.
Indeed the square deviations at tolerance $A\sqrt{ds}$ have
probability at most $2\exp(-c A^2s)$ for fixed large $A$, the
nets have log size $O(w)$ and $s/\sqrt d=O(\sqrt s)$.
These errors combine by block orthogonality. The removed Gaussian
coefficients in the left basis form a staircase of independent
standard normals and zeros, since the next projection uses a known
basis. Every fixed unit bilinear form has variance at most one.
Two quarter-nets of total log size $O(s)$ give operator norm
$O_p(\sqrt s)$ here too. Multiply by the coefficient frame of
Frobenius norm $\sqrt r$. This quantitative form of the construction
in \citet[Section 4.1]{access} permits the output coordinates to
depend on the full history.

Consider a ball of radius $a$ at $z$ and fix the coefficients first. Put $\Sigma_j=L_j^\top L_j$. Aim at successive row increments $z^\top\Sigma_j$, which sum to $z^\top$. Start with $p_0=1$ and all $n$ rows. After term $j$ keep a row only if its increment is within $a2^{-j-1}$ of that target. Whiten on the range of $\Sigma_j$ by $M_j=(\Sigma_j^\dagger)^{1/2}$. All row differences lie in the range. Since $U_j^\top U_j\preceq\Sigma_j$ we have
\[
      \|(\sqrt d\,D_{j-1}U_j-\mathbf 1 z^\top\Sigma_j)M_j\|_F^2
                                    \le 2dr+2n\|z\|^2 .
\]
Given at least $n p_{j-1}$ survivors, half this number have whitened shift of norm at most $C_0/\sqrt{p_{j-1}}$. Independently on these rows the whitened Gaussian is standard on the range, so the probability of success per row is at least
\[
                      c_{a,r} 2^{-jr}\exp(-C_1/p_{j-1}).
\]
Indeed undoing the whitening cannot enlarge the distance. At rank zero success is automatic. Choose $p_j=\exp(-C_2/p_{j-1})$ with sufficiently large $C_2$ so the lower bound exceeds $4p_j/p_{j-1}$ at every step, using $p_{j-1}\le 2^{1-j}$. A conditional binomial tail gives failure probability at most $\exp(-c n p_j)$ for retaining $n p_j$ rows.

Write $x=n/w$ and put $e_0=1$, $e_{k+1}=\exp(e_k)$. For some fixed $k_0$, $2C_2/p_j\le e_{j+k_0}$ by induction. Thus $p_{m+1}\ge1/\log x$ for $m\le\log^* x-C$ and large enough $C$. A net of mesh $1/\log x$ on the coefficient frames has log cardinality $O_r(s\log\log x)=o(n/\log x)$, so the row estimate holds for the whole net. The linear map from coefficients to the array has operator norm $O_p(\sqrt n)$ by orthogonality and the Gaussian norm bound. For every net point $n/\log x$ rows end within $a/2$ of $z$. Moving all these rows out of the ball takes order at least $\sqrt{n/\log x}$ in Frobenius norm. The net and representation errors together are $o_p(\sqrt{n/\log x})$. In particular use $r=1$ and the ball $(-a,a)$ for the band.
For uniformly bounded lists, take the ball far enough away to preclude matching at the given accuracy.

\subsection{Achievability with fresh columns}
It suffices to improve the stable construction in Theorem~\ref{th:worstrow}. Take the matched lists there and fix a target maximum discrepancy $\tau>0$ from the second list. Reserve a small fraction $\beta$ of the columns for successive independent corrections. The initial stable construction on the other columns still gives a matching of root mean square error at most
\[
                         \epsilon_0=C_0\beta
\]
with high probability for a fixed $C_0$. Indeed keep the same displacement experiment and replace $u$ by $u\sqrt{1-\beta}$, at cost at most $\sqrt r\,u(1-\sqrt{1-\beta})$ in $W_2$. Use approximation errors at most $\beta$ throughout the initial construction, with its fixed number of rounds allowed to depend on $\beta$. At initialization and at every new step discard the coordinates of each transpose answer outside the block in use. Condition only on information thus retained. This ensures independence of unused blocks. Keep this ordered array $Y$ of matched targets fixed for all corrections.

Write $R_t(V)$ for the array obtained by subtracting the projection of each row on the radius $t$ ball. At the start of step $j\ge0$, write $Q$ for the current frame, supported on columns already used. Maintain
\[
      \|R_{t_j}(\mat Q-Y)\|_n\le\epsilon_j,\qquad
      t_0=0,\quad t_{j+1}=t_j+h_j,\quad h_j=\tau 2^{-j-2}.
\]
With $x=n/w$ set $b_n=\max(n^{-1/4},x^{-4})$ and take $\epsilon_{j+1}=\max(b_n,\exp(-1/\sqrt{\epsilon_j}))$. On reaching $b_n$ process one last such step if $b_n=n^{-1/4}$, and use the local procedure below otherwise. 
Let $\eta_j$ be this recursion without the floor and $J$ the first
index with $\eta_J\le b_n$. By decreasing $\beta$ we can arrange
$\eta_{j+1}\le\eta_j/8$ and $1/\eta_j\ge e_{j+k}^4$ for some large
fixed $k$, by induction using $e_{j+k}^2\ge4e_{j+k}$.
Thus $J\to\infty$, $J\le\log^*x+O(1)$ and $2^J=x^{o(1)}$.
Before the floor,
\[
 \sup_{1\le j<J}2^j\epsilon_j/\beta\le 2\eta_1/\beta=o_\beta(1),
 \qquad \sup_{0\le j<J}8^j\epsilon_j^{3/2}/\beta
                       \le C_0^{3/2}\sqrt\beta .
\]
These are bounds as $\beta\downarrow0$. If a fresh step at $J$
is required, then $\epsilon_J=n^{-1/4}$. At fixed $\beta$ both
$2^J n^{-1/4}/\beta$ and $8^J n^{-3/8}/\beta$ vanish, as does
$2^{3J/2}n^{-1/4}\sqrt{\log n}/\sqrt\beta$. This treats the last
step even when the floor interrupts the geometric decrease.

At step $j$ use a fresh block $X_j$ of $d_j=\lfloor\beta 2^{-j-2}d\rfloor$ columns and $r$ further fresh columns $X'_j$ for orthogonal completion. Put
\[
       s_j=C_1\epsilon_j/\sqrt{\beta 2^{-j}},\qquad
       E=-R_{t_j+h_j/2}\big(\sqrt{1-s_j^2}\,\mat Q-Y\big)
\]
with $C_1$ sufficiently large depending on $u,r$, chosen before $\beta$. We have $s_j<1/2$ and $\|E\|_n\le 2\epsilon_j$. For $j\ge1$ this follows from the uniform bound $\|\mat Q\|_n\le C_r$ (constants may depend on $u$) and $C_r s_j^2\le\epsilon_j$, by the fast decrease of $\epsilon_j$ up to the last step. At $j=0$ the support fraction of $E$ is $O(\beta^2)$ by the initial error and $s_0^2=O(\beta)$. On such sets $\mat Q$ has arbitrarily small normalized energy by comparison with $Y$ and uniform integrability of the lists. Thus the extra error from shrinking the frame on this support is at most $\epsilon_0$ for small $\beta$. These comparisons can use just the operator norm bound on columns read so far.

Let $B$ be an orthonormal basis of the column space of $E$. Query $W=X_j^\top B$ and set
\[
       V=W(W^\top W)^{-1}B^\top E,\qquad
       V'=(s_j^2 I-V^\top V)^{1/2}.
\]
Use the empty matrix convention at zero rank. With high probability simultaneously at these steps $W^\top W/d_j$ is within $o(1)$ of identity by conditional Gaussian concentration and fixed width. Hence $\|V\|_{\op}\le s_j$ by the choice of $C_1$. Return the old frame on failure of the inverse or square root. Combine the shrunk old frame and the two new blocks $V,V'$ to make a frame exactly. Query its new contribution by one forward product. Conditionally on the past and $W$ the new projection is
\[
             \sqrt{1-s_j^2}\,\mat Q+E+\mathcal Z ,
\]
where $\mathcal Z$ is centered Gaussian with joint covariance operator bounded by $s_j^2 I$. Indeed the fresh fluctuations are the sum of a Gaussian matrix projected off $B$ and multiplied by $V$, and the independent $X'_j V'$.

The next residual norm is at most $\|R_{h_j/2}(\mathcal Z)\|_n$. Its expectation is at most $C_r s_j\exp(-c_r h_j^2/s_j^2)$ by row tails. This is at most $\epsilon_{j+1}/2$ by choosing $\beta$ small, since $\epsilon_j^{3/2}\ll\beta 8^{-j}$ uniformly through the steps. The normalized norm is $1/\sqrt n$-Lipschitz, so conditional Gaussian concentration gives failure probability at most $\exp(-c\sqrt n)$ using the floor on $\epsilon_{j+1}$. At the last fresh step $j=J$ when $b_n=n^{-1/4}$ we have $s_j\sqrt{\log n}=o(h_j)$ and a union bound gives maximum row error below $\tau$. This proves simultaneous success of these steps with high probability. Each correction takes a transpose product followed by a forward product, with consecutive steps sharing a round boundary.

\lead{Finishing with one parallel request.}
If $b_n=x^{-4}>n^{-1/4}$, write $U=\mat Q$ for the current known array. Read $w$ unused columns $Z$ by one forward request. There is room since $w=o(n)$ and the earlier blocks use only half of the reserve up to $o(n)$. With high probability $\|Z\|_{\op}\le L\sqrt n$ and $\|Z^\top v\|\ge c\sqrt w\|v\|$ on every support of at most $k=\lceil n/x^3\rceil$ rows. Use a quarter-net for the quadratic forms of $Z_I Z_I^\top/w-I$ on each support $I$ of size $k$ and the chi-square tail. The log size $O(k\log(en/k))$ is $o(w)$.

For $\|V\|_F\le x^{-2}$ set
\[
       S(V)=(I-V^\top V)^{1/2},\qquad
       E(V)=R_{3\tau/4}(U S(V)+ZV-Y).
\]
The frame stacks $Q S(V)$ and $V$ on the two column groups. The support fraction of $E(V)$ is $O(x^{-4})$ because the perturbation in normalized Frobenius norm is $O(x^{-2})$ and $U-Y$ is within $x^{-4}$ in that norm of the rowwise $\tau/2$ ball. Thus for $H=Z^\top E(V)/n$ we have
\[
        c x^{-1/2}\|E(V)\|_n\le\|H\|_F\le L\|E(V)\|_n .
\]
Start at zero, take $V^+=V-\gamma H$ with fixed small $\gamma>0$, and abort if the ball would be left. Comparing with the previous rowwise projections gives
\[
 \|E(V^+)\|_n\le
 \|E(V)-\gamma ZH\|_n+\|U(S(V^+)-S(V))\|_n .
\]
The first term squared is at most $\|E(V)\|_n^2-\gamma\|H\|_F^2$ for $\gamma\le1/L^2$. The second term is at most $C\gamma x^{-2}\|H\|_F$ on the ball, since the square root is Lipschitz near identity. The residual thus contracts by a factor at most $1-c'/x$. The preceding contractions place the next iterate within $O(x\|E(0)\|_n)=O(x^{-3})$ of zero, which closes the induction. After $O(x\log n)$ local steps the unnormalized residual norm is at most $\tau/4$. No further queries are needed.

\lead{Stability.}
The last local correction changes the frame by $o(1)$ in norm. For stability at each fixed earlier step, $V$ differs by $o_p(1)$ in Frobenius norm from $X_j^\top E/d_j$ by the same Gaussian Gram estimate. This comparison removes any discontinuity in the choice of $B$, even at singular $E^\top E$. The latter product is stable by the operator bounds, stability of the previous frame and targets and the nonexpansive residual. The square root on bounded positive matrices is uniformly continuous. Finally the total frame movement after any fixed prefix is at most a constant times the sum of the remaining $s_j$, which tends to zero uniformly in the dimension limit as the prefix grows. This proves stability. For the band choose a law supported beyond a strictly larger margin by the dilation argument. Its empirical approximations can be chosen with the same property, so the construction applies with $\tau$ smaller than the slack.\fin

\section{Scope of verification}\label{sec:scope}

The accompanying \href{https://github.com/joshnunley/empty-bands/tree/454d7fea1e442053996ce3bd93623ab2405ec497}{Lean development}
proves the results below in Lean~4 with Mathlib. It uses the companion
developments for \citet{access} and \citet{full} and no axioms beyond the
three standard ones of Lean.

\lead{Unrestricted search.}
The price formula~\eqref{eq:bandprice} is proved for this model, with the
prices of Section~\ref{sec:region} as well as with all positive continuous
nondecreasing prices whose reciprocal is concave. The capacity
$\alpha_{\rm all}(a)$ exists for every $a$, is given
by~\eqref{eq:bandprice} and satisfies~\eqref{eq:bandall}. The first
assertion of Theorem~\ref{th:worstrow} is proved for every $r\ge1$. The description of the possible weak limits
from \citet{full} is itself proved in the companion development.

\lead{Matrix products.}
For procedures that request a total of $o(d)$ columns of the products
$XV$ and $X^\top H$, with any seed and any number of rounds, all of the
following is proved. The capacity
$\alpha_{\rm st}(a)$ exists for every $a$ and is given
by~\eqref{eq:bandprice}, and~\eqref{eq:bandstable} holds.
Theorem~\ref{th:worstrow} holds with both of its bounds, the number of
rounds and its converse for bounded lists. So does
Theorem~\ref{th:bandround}.

\lead{Stable procedures.}
Lemma~\ref{lem:rowpatch} is proved, including its assertion about noise
stability. The procedures in Theorems~\ref{th:bandround}
and~\ref{th:worstrow} are proved to be stable, and one procedure without a
seed meets both restrictions, below the capacity and at every larger
tolerance. The lower bounds are proved for the class of all stable
procedures.

\lead{Scalar queries.}
For procedures with $o(nd)$ adaptive scalar queries and any seed, the
capacity is again proved to be $\alpha_{\rm st}(a)$, and
Theorem~\ref{th:worstrow} holds with its bounds on the tolerance. For the
lower bounds the queries are replaced by matrix products with a total of
$o(d)$ columns, as in Theorem 10 of \citet{zhangsun}. That simulation
theorem is proved in Lean as well, with a different argument.

\lead{Regions.}
Both regions of Section~\ref{sec:region} are proved to be weakly compact for
every $r$. The Lean statements about $\cL_r(u)$ use the closure in $W_2$ of
the output laws in Theorem 1 of \citet{access}. The one-schedule theorem in
Section 8 of that paper says that this closure is the region defined by
prices in Section~\ref{sec:region}. It is proved in Lean in both
directions, together with the statement that one sequence of displacements
suffices for all prices.

No result of another paper enters the Lean proofs as a hypothesis.

\lead{Constants.}
Section~\ref{sec:control} is proved with $1/36\le\mathfrak m\le8$, and
Proposition~\ref{prop:mass} is proved with the constants stated. No
numerical estimate of a capacity or simulation enters any proof.

\lead{Differences from the text.}
The Lean proof of the upper bound in Theorem~\ref{th:bandround} keeps the
correction on fresh columns but uses a simpler construction. Each frame
column has its own block of fresh columns and one more entry that completes
its length, the residual is a soft threshold in every entry, and no local
descent is needed at the end. For $w\ge\sqrt n$ the last corrections use $w$
fresh columns that are read by one forward request. In the
upper bound of Theorem~\ref{th:worstrow}, Lean matches the rows to the list
through a fixed number in $[0,1]$ for each row instead of an order by cells.

\lead{Contributions.}
Joshua Nunley directed the research. OpenAI Codex (GPT-6) contributed
extensively to the mathematical arguments, the manuscript, formal proofs
and technical reviews. Claude (Anthropic) formalized the results in Lean
(145 of 151 modules), working from the written proofs by Codex, which also
wrote the remaining modules. The iteration in the proof of
Lemma~\ref{lem:rowpatch}, the simpler construction for
Theorem~\ref{th:bandround} and the Lean proof of the simulation theorem of
\citet{zhangsun} are by Claude, which also revised this section.
Model review is separate from human checking.

\begingroup\small
\setlength{\bibsep}{3pt plus 1pt}

\endgroup

\end{document}